\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1.2in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tcolorbox}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true, allcolors=blue!45!black,
  pdftitle={Exactness of global sections on D-modules and nefness of the tangent bundle},
  pdfsubject={A proof by reduction to positive characteristic},
  pdfkeywords={D-modules, D-affinity, nef tangent bundle, crystalline differential operators}
}

\newcommand{\D}{\mathcal{D}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\cris}{\mathrm{cris}}
\DeclareMathOperator{\Sym}{Sym}

\makeatletter
\newcommand{\answerheading}{\@startsection{section}{1}{0pt}%
  {-20.029pt}{5.475pt}{\normalfont\large\bfseries}*}
\newcommand{\stepheading}{\@startsection{subsection}{2}{0pt}%
  {-14.235pt}{3.285pt}{\normalfont\normalsize\bfseries}*}
\renewcommand{\section}{\@startsection{section}{1}{0pt}%
  {-22.994pt}{8.052pt}{\normalfont\large\bfseries}}
\makeatother

\begin{document}

\begingroup
\centering
{\Large\bfseries\boldmath
  Exactness of global sections on \(\D\)-modules\\[3pt]
  and nefness of the tangent bundle\par}
\vspace{8pt}
{\small\itshape A chat excerpt, typeset and lightly edited for readability\par}
\endgroup

\begin{tcolorbox}[
  colback=black!3, colframe=black!22.5, boxrule=0.4pt, arc=2pt,
  boxsep=1mm, left=9pt, right=9pt, top=7pt, bottom=7pt,
  before skip=25.806pt, after skip=0pt
]
\textbf{Question.} Assume \(X\) is a smooth projective variety over
\(\mathbb{C}\) such that the global sections functor on the category of
\(\D\)-modules on \(X\) is exact and conservative. Is the tangent bundle
of \(X\) nef?
\end{tcolorbox}

\answerheading{Answer}

Yes. In fact, exactness alone suffices. I do not know a reference for this
implication, but here is a proof by reduction to positive characteristic.

Throughout, we consider left \(\D_X\)-modules.

\stepheading{Step 1. Finitely many global operators}

There exist finitely many \(P_i\in\Gamma(X,\D_X)\) such that
\begin{equation}\label{eq:operators}
  \D_X^{\leq 1} \;\subseteq\; \sum_i P_i\,\OO_X.
\end{equation}
The side on which \(\OO_X\) acts is important.

Indeed, choose a sufficiently ample line bundle \(L\) such that both \(L\)
and \(\D_X^{\leq 1}\otimes_{\OO_X} L\) are globally generated, using the
right \(\OO_X\)-module structure on differential operators.

A surjection \(\OO_X^{\oplus r}\twoheadrightarrow L\) induces a surjection
of left \(\D_X\)-modules
\[
  \D_X^{\oplus r} \;\twoheadrightarrow\; \D_X\otimes_{\OO_X} L.
\]
By exactness of global sections, we can lift a finite set of global generators
of \(\D_X^{\leq 1}\otimes_{\OO_X} L\) through this map. The components of these
lifts give the desired \(P_i\), as one sees by locally trivializing \(L\).

\stepheading{Step 2. Spreading out and reducing modulo \(p\)}

Spread out \(X\) and the identities \eqref{eq:operators} over a finitely
generated \(\mathbb{Z}\)-subalgebra of \(\mathbb{C}\). This involves only
finitely many identities on a finite affine cover, all in bounded-order
pieces of the enveloping algebra of the tangent Lie algebroid.

\newpage

Consequently, after localization, every geometric closed fiber \(Y\) satisfies
\begin{equation}\tag{\(1'\)}\label{eq:reduction}
  \D_Y^{\cris,\,\leq 1} \;\subseteq\; \sum_i \overline{P}_i\,\OO_Y,
\end{equation}
where we use crystalline differential operators (that is, without divided powers).

It follows that \(\D_Y^{\cris}\) is globally generated as a right
\(\OO_Y\)-module. Indeed, argue by induction on the order. If locally
\(P=\sum_j Q_j a_j\) with \(Q_j\) global operators, then for any local
vector field \(\xi\),
\[
  P\xi \;=\; \sum_j Q_j\,(a_j\xi).
\]
Each \(a_j\xi\) has order at most one, so applying \eqref{eq:reduction}
again proves the assertion.

\stepheading{Step 3. Nefness in positive characteristic}

Let \(F\colon Y\to Y^{(1)}\) be the relative Frobenius, and let
\[
  \pi\colon T^*Y^{(1)} \longrightarrow Y^{(1)}
\]
be the projection. By Bezrukavnikov--Mirkovi\'c--Rumynin
\cite[Lemma~1.3.2 and Theorem~2.2.3]{BMR}, there is an Azumaya algebra
\(\A\) on \(T^*Y^{(1)}\) such that
\[
  F_*\D_Y^{\cris} \;\simeq\; \pi_*\A.
\]

The reduced trace
\[
  \A \;\twoheadrightarrow\; \OO_{T^*Y^{(1)}}
\]
is surjective, since \'etale locally it is the ordinary matrix trace.
This holds even when the characteristic divides the degree of the Azumaya algebra.

Since \(\pi\) is affine, Step 2 therefore gives surjections of
\(\OO_{Y^{(1)}}\)-modules
\[
  \bigoplus_I F_*\OO_Y \;\twoheadrightarrow\; F_*\D_Y^{\cris}
    \;\twoheadrightarrow\; \Sym^\bullet T_{Y^{(1)}}.
\]
The first map is linear over \(\OO_{Y^{(1)}}\) because \(p\)th powers are central.

Choose a line bundle \(H\) sufficiently ample that \(F_*\OO_Y\otimes H\)
is globally generated. We conclude that
\[
  \Sym^m T_{Y^{(1)}}\otimes H
\]
is globally generated for every \(m\geq 0\), with the same \(H\).

Thus, for any morphism \(f\colon C\to Y^{(1)}\) from a smooth projective
curve and any line bundle quotient \(f^*T_{Y^{(1)}}\twoheadrightarrow Q\),
we have
\[
  m\deg Q + \deg f^*H \;\geq\; 0
\]
for every \(m\). Hence \(\deg Q\geq 0\), proving nefness.

\newpage

\stepheading{Step 4. Back to characteristic zero}

If \(T_X\) were not nef, we could spread out a curve and a negative-degree
line bundle quotient witnessing this failure. After further localization,
the quotient would remain surjective and its degree would remain negative
on every geometric closed fiber, contradicting Step 3. (Degree is preserved
by constancy of Euler characteristic in proper flat families.)

Therefore \(T_X\) is nef.\hfill\(\square\)

\stepheading{Remark}

The key point is that we never need \(\D\)-affinity itself to survive
reduction modulo \(p\). We only spread out the finite collection of
identities \eqref{eq:operators}.

\end{document}